\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.1in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Automorphic Induction and Base Change for Cubic Extensions in Every Rank},
 pdfauthor={Sayed Barez},
 pdfsubject={Strong isobaric transfer and the global converse theorem for general linear groups}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}[section]
\newtheorem{prop}[lem]{Proposition}
\newtheorem{cor}[lem]{Corollary}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathbb A}
\newcommand{\BC}{\mathrm B}
\newcommand{\AI}{\mathrm I}
\newcommand{\cL}{\mathcal L}
\newcommand{\cJ}{\mathcal J}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\rec}{rec}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ord}{ord}
\allowdisplaybreaks[2]
\title{Automorphic Induction and Base Change\\for Cubic Extensions in Every Rank}
\author{Sayed Barez}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We construct automorphic induction and base change for every cubic extension of number fields, including nonnormal extensions, in every rank. For a unitary cuspidal input the output is a positive isobaric sum of unitary cuspidal representations. The local parameters agree at every place, including monodromy at ramified finite places. The two transfers are constructed simultaneously. In the nonnormal case their composites are expressed using quadratic transfers. A pole in a twisting family allows us to remove one constituent and recover positivity by Rankin--Selberg duality. In the absence of poles we use a half-rank global converse theorem, proved here from the full mirabolic projection identity by Fourier inversion on unipotent subgroups.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $E/F$ be a finite extension of number fields. Write $G_n=\GL_n$
and let $\rec_v$ denote the local Langlands parameter in the usual
automorphic normalization. At finite places we use Frobenius-semisimple
Weil--Deligne parameters, written as representations of
$W_{F_v}\times\SL_2(\C)$. At infinite places we use the Weil group.
Induction and restriction act on the Weil group and keep the
auxiliary $\SL_2$ at finite places.

\begin{thm}[Cubic transfer]\label{th:main}
Let $[E:F]=3$, with no normality assumption.
\begin{enumerate}
\item For every unitary cuspidal automorphic representation $\pi$ of
$G_n(\A_F)$ there is a unique positive isobaric sum $\BC_{E/F}\pi$
of unitary cusps on $G_n(\A_E)$ such that for every $w\mid v$,
\begin{equation}\label{eq:bc}
 \rec_w((\BC_{E/F}\pi)_w)
             \simeq\Res_{W_{E_w}}^{W_{F_v}}\rec_v(\pi_v).
\end{equation}
\item For every unitary cuspidal automorphic representation $\tau$ of
$G_m(\A_E)$ there is a unique positive isobaric sum $\AI_{E/F}\tau$
of unitary cusps on $G_{3m}(\A_F)$ such that for every $v$,
\begin{equation}\label{eq:ai}
 \rec_v((\AI_{E/F}\tau)_v)
       \simeq\bigoplus_{w\mid v}\Ind_{W_{E_w}}^{W_{F_v}}\rec_w(\tau_w).
\end{equation}
\end{enumerate}
Both assertions hold in every positive rank. Repeated constituents
are allowed.
\end{thm}

Here a positive isobaric sum is a finite multiset of unitary cuspidal
representations, each occurring with nonnegative integral multiplicity.
Its rank is the sum of the ranks, counted with multiplicity. The
local parameter of the sum is the direct sum of the local parameters.
Theorem~\ref{th:main} imposes no algebraicity, regularity at infinity,
or irreducibility condition on a restricted parameter. In particular
the output may have several cuspidal constituents.

\begin{cor}\label{cor:tower}
The same conclusions hold for an extension obtained by a tower of
quadratic and cubic steps, with the induced rank multiplied by the
degree of the tower. The operations are additive on isobaric sums
and commute with norm twists.
\end{cor}

\subsection{Background and method}

Arthur and Clozel \cite{ac} developed cyclic base change and
automorphic induction for general linear groups. Jacquet,
Piatetski-Shapiro and Shalika \cite{jpss} treated nonnormal cubic
lifting in rank two. For related converse-theorem arguments see
Wang \cite[Proposition~3.7]{wang}. Goel \cite{goel} studies nonnormal
intermediate fields in solvable extensions under arithmetic hypotheses.

For a nonnormal cubic $E/F$, let $L$ be the normal closure and $K$
the quadratic resolvent. The fields $E$ and $K$ correspond respectively
to a subgroup of order two and the alternating subgroup of $S_3$.
A descent from $L$ would have to recover the correct local parameters
over the smaller fields. We instead work with the two composites
$\BC\AI$ and $\AI\BC$. Both are available using only quadratic
transfers, by the two identities in Proposition~\ref{prop:composites}.

The argument has two branches. When all required twists are entire,
a global converse theorem gives a cusp. When a pole occurs, an
already constructed transfer contains a prescribed constituent.
Removing one copy gives a signed expression in lower ranks. Pairing
it against each possible negative constituent forces its multiplicity
to be nonnegative. The key numerical fact is
\begin{equation}\label{eq:return}
 \left\lfloor\frac{\lfloor 3m/2\rfloor}{2}\right\rfloor
                 =\lfloor 3m/4\rfloor<m .
\end{equation}
Thus constructing induction in rank $m$ only needs earlier inductions
when the intervening base changes are constructed first.

The analytic argument develops the flag method of \cite{barez}.
Chai \cite{chai} also studies the half-rank converse by root exchange.
Our proof starts from the projection identity of Cogdell and
Piatetski-Shapiro \cite{cps1,cps2}, in the formulation of
Jacquet and Liu \cite[Theorem~2.2]{jl}. We keep all rectangular
variables of that projection. Sections~\ref{sec:analytic}--\ref{sec:invert}
supply the proof of the converse theorem used in the transfer.

\section{Parameters, twists and signed lists}\label{sec:parameters}

For a number field $F$, let $\cL_F$ be the free abelian group on
isomorphism classes of unitary cuspidal automorphic representations
of the groups $G_n(\A_F)$, $n\ge1$. Its positive cone consists of
the isobaric lists, including the empty list of rank zero. Write
$X^\vee$ for the termwise contragredient and $X[u]$ for the twist
by $|\det|_{\A_F}^{iu}$, $u\in\R$. Extend the rank additively.
The integral pairing on $\cL_F$ is
\[
        (X,X')_F=\sum_{\pi}m_X(\pi)m_{X'}(\pi),
\]
where $m_X(\pi)$ denotes the signed multiplicity of $\pi$.

At first $\BC$ and $\AI$ denote only the operations on local
parameters on the right of \eqref{eq:bc} and \eqref{eq:ai}, in
degree $d=[E:F]$. We use the same notation for a global list
realizing the resulting family once existence is known. Equality
of signed local parameters means equality in the free abelian group
on irreducible Weil blocks, including the auxiliary $\SL_2$ modules.
An equality between positive lists there is an isomorphism of
parameters by semisimplicity. No global Weil parameter for an
automorphic representation is required.

\subsection{The local conditions for the converse theorem}

\begin{lem}\label{lem:local}
For a unitary cuspidal input, both formal operations give generic
unitarizable local representations at every place. The resulting
restricted product has automorphic central character. At almost every
finite place the absolute values of its Satake roots and their inverses
are bounded by $q_v^{1/2}$, where $q_v$ is the residue cardinality
of the output field at that place.
\end{lem}

\begin{proof}
The local components of a unitary cusp are generic and unitarizable.
In the generic unitary classification for $\GL_n$, their parameters
are sums of tempered blocks together with pairs
\[
                 \rho|\,\cdot\,|^x\ \oplus\
                 \rho|\,\cdot\,|^{-x},\qquad 0<x<1/2 ,
\]
with $\rho$ tempered. At finite places a tempered block has bounded
Weil part and may have a nontrivial special factor on $\SL_2$.
We use the classification in \cite[\S\S8, 15]{br} and the block
conventions of \cite[\S2.3]{goss}. Conversely, the products built
from these tempered and complementary blocks are generic and
unitarizable. Repetition of a block is permitted.

Restriction to a finite-index Weil subgroup preserves boundedness.
For induction one uses the sum of the invariant inner products on
the finitely many coset spaces. Both operations commute with
normalized norm powers since the Weil norm restricts to the Weil
norm upstairs. They also commute with duality and preserve the
special factors. The argument applies to $W_\C\subset W_\R$ and to
split archimedean algebras. It proves the first assertion and the
stated bounds at good places.

For base change the central character is $\omega_\pi\circ N_{E/F}$.
For induction of a rank-$m$ representation it is
\begin{equation}\label{eq:cc}
             \omega_\tau|_{\A_F^\times}\,\Delta_{E/F}^{\,m},
\end{equation}
where $\Delta_{E/F}$ is the sign character of the permutation
action on the embeddings of $E$. Indeed the determinant of induction
is the transferred determinant times the determinant of the
permutation representation raised to the input rank. Local class
field theory identifies transfer with the inclusion of base-field
id\`eles. The local signs are the components of a global quadratic
character, possibly trivial. This proves automorphy of the central
characters.
\end{proof}

\subsection{The projection formula for complete factors}

Use a nontrivial additive character $\psi_F$ of $\A_F/F$ and the
character $\psi_E=\psi_F\circ\operatorname{Tr}_{E/F}$ upstairs.
Write $\Lambda_F$ for the completed product of standard local
Rankin--Selberg factors, with all archimedean and ramified places
included. On signed lists use multiplicativity, so that a negative
coefficient gives a reciprocal.

\begin{lem}\label{lem:projection}
For parameter families $X$ over $F$ and $Y$ over $E$ occurring here,
\begin{equation}\label{eq:projection}
       \Lambda_E(s,\BC X\times Y^\vee)
                  =\Lambda_F(s,X\times(\AI Y)^\vee)
\end{equation}
on a sufficiently far right half-plane. The corresponding global
epsilon factors agree, as do those for the dual families.
\end{lem}
\begin{proof}
For each $w\mid v$, let $\phi_v,\rho_w$ be the parameters.
The tensor identity
\[
 \phi_v\otimes\Ind_{W_{E_w}}^{W_{F_v}}\rho_w^\vee
   \simeq
 \Ind_{W_{E_w}}^{W_{F_v}}
   \big((\phi_v|_{W_{E_w}})\otimes\rho_w^\vee\big)
\]
holds with the diagonal auxiliary $\SL_2$ action. Apply local
Langlands compatibility with pair factors and induction of Artin
factors \cite{wedhorn,deligne}. Multiplication over $w\mid v$ gives
the $L$-factor identity. The bounds in Lemma~\ref{lem:local} imply
absolute convergence sufficiently far to the right, including
after each fixed cuspidal twist.

For epsilon factors the ratio at $v$ is
$\prod_{w\mid v}\lambda(E_w/F_v,\psi_v)^{\rk X\,\rk Y}$,
using the convention that $\lambda$ is the induction constant.
The product of these constants over all places is one. In the cases
needed here this follows already by applying induction to the trivial
character. The associated permutation parameter has completed
$L$-function $\Lambda_E(s,\one)$. For a cyclic step it is a sum of
characters. For a nonnormal cubic it is the sum of a character and
an induction from the quadratic resolvent, as shown below. In the
latter case quadratic transfer is established first. Comparing the
functional equations for these actual lists with the zeta functional
equation over $E$ gives the product identity. Equivalently this is
the global product formula for the induction constants. The same
calculation applies to duals.
\end{proof}

\begin{lem}[Adjunction for signed realizations]\label{lem:pair}
If $X,Y$ are actual signed lists and the parameters $\BC X,\AI Y$
are realized by signed lists $Z,W$, respectively, then
\begin{equation}\label{eq:pair}
                              (Z,Y)_E=(X,W)_F .
\end{equation}
\end{lem}
\begin{proof}
For unitary cusps the order of pole at $s=1$ of the completed pair
product with the second input dualized is one for identical cusps
and zero otherwise. This uses the simple pole and nonvanishing on
the line $\operatorname{Re}s=1$ in Rankin--Selberg theory
\cite[Theorems~4.1--4.3]{cog}. Extending the orders additively gives
the indicated pairings for signed lists, where a zero is counted
as a negative pole order. Apply meromorphic continuation to
\eqref{eq:projection} for these realizations and compare the orders
at one. No vertical-strip bound on a reciprocal is needed.
\end{proof}

In particular two positive lists with identical local parameters
coincide. One can either test against every unitary cusp as above
or use isobaric strong multiplicity one.

\section{The two composite operations}\label{sec:composites}

The operations $\BC\AI$ on lists over $E$ and $\AI\BC$ on lists over
$F$ can be realized without having constructed either individual
transfer for $E/F$. This is the starting point for the induction on
rank.

\begin{prop}\label{prop:composites}
If $E/F$ is cyclic of degree two or three, then
\begin{equation}\label{eq:cyclic}
 \BC\AI Y=\sum_{\gamma\in\Gal(E/F)}Y^\gamma,\qquad
 \AI\BC X=\sum_{\xi\in\widehat{\Gal(E/F)}} X\otimes\xi .
\end{equation}
For nonnormal cubic $E/F$, let $L$ be its normal closure and $K$ the
quadratic subfield. Choose a generator $\sigma$ of $\Gal(L/K)$ and
a nontrivial character $\chi$ of this cyclic group, also viewed as a
Hecke character of $K$. Then
\begin{equation}\label{eq:s3}
 \begin{aligned}
  \BC\AI Y &=Y+\AI_{L/E}\big((\BC_{L/E}Y)^\sigma\big),\\
  \AI\BC X &=X+\AI_{K/F}\big((\BC_{K/F}X)\otimes\chi\big).
 \end{aligned}
\end{equation}
These are identities at every place. The right sides of
\eqref{eq:s3} are positive lists for positive inputs once the
quadratic case is known.
\end{prop}

\begin{proof}
For a cyclic extension restriction of induction gives the sum of
field conjugates. Induction of restriction tensors by the regular
permutation representation, which decomposes into the quotient
characters. At a split place the sums are read over the factors of
the completed algebra. This gives \eqref{eq:cyclic}.

For a nonnormal cubic the Galois group of $L/F$ is $S_3$. Let
$H=\Gal(L/E)$, a subgroup of order two. Its orbits on $S_3/H$
have sizes one and two. At the level of \'etale algebras this gives
\[
 E\otimes_F E\simeq E\times L,\qquad
                a\otimes b\longmapsto(ab,a\,\sigma(b)).
\]
Mackey restriction of induction gives the first line of
\eqref{eq:s3}, with the convention that the conjugate corresponds
to the second embedding in this formula. Replacing $\sigma$ by its
inverse produces an $H$-conjugate choice and the same induction.
For the second line the permutation representation satisfies
\begin{equation}\label{eq:permutation}
       \C[S_3/H]\simeq\one\oplus\Ind_{C_3}^{S_3}\chi,
                   \qquad C_3=\Gal(L/K).
\end{equation}
Its character at the identity, a transposition and a three-cycle is
$(3,1,0)$, the sum of $(1,1,1)$ and $(2,0,-1)$. Tensoring
\eqref{eq:permutation} with the parameter of $X$ and applying the
projection formula proves the second line.

To check the local statements, tensor the \'etale algebra identity
with each completion and restrict the permutation identity to each
decomposition group. Mackey's formula then sums over exactly the
completions in \eqref{eq:ai}. These operations commute with the
auxiliary $\SL_2$, so the identities include all monodromy blocks,
also at ramified places. Both $L/E$ and $K/F$ are quadratic.
\end{proof}

\section{Simultaneous induction on the rank}\label{sec:recursion}

We state the analytic criterion used below. Its proof occupies the
remaining sections. The hypotheses are formulated for a restricted
product, before automorphy has been established.

\begin{thm}[Half-rank converse]\label{th:converse}
Let $\Pi=\bigotimes'_v\Pi_v$ be an irreducible generic restricted
product for $G_n(\A_F)$ with $n\ge2$, unitarizable local factors
and automorphic central character. Assume polynomial bounds on the
unramified Satake roots and their inverses in the residue cardinality.
For every unitary cuspidal $\tau$ of rank
$1\le j\le\lfloor n/2\rfloor$, assume that the completed products for
$\Pi\times\tau$ and $\Pi^\vee\times\tau^\vee$ converge sufficiently
far to the right, extend to entire functions bounded in finite
vertical strips, and satisfy
\begin{equation}\label{eq:fe}
 \Lambda_F(s,\Pi\times\tau)
  =\eps_F(s,\Pi\times\tau,\psi_F)
                   \Lambda_F(1-s,\Pi^\vee\times\tau^\vee).
\end{equation}
Then $\Pi$ is cuspidal automorphic with the specified local factors.
\end{thm}

All unitary twists include arbitrary imaginary norm powers. Twists
by other complex powers reduce to these by translation of $s$.
We refer to the analytic conditions in Theorem~\ref{th:converse}
as the complete twist conditions.

\subsection{The restriction step}

\begin{lem}\label{lem:rest}
Fix $d\in\{2,3\}$. Assume the composites of Proposition~\ref{prop:composites}
are available. Suppose $\BC$ has been constructed in all ranks below
$r$ and $\AI$ in all input ranks at most $\lfloor r/2\rfloor$.
Then $\BC X$ is a positive isobaric list for every rank-$r$ unitary
cusp $X$ over $F$.
\end{lem}

\begin{proof}
Rank one is norm pullback. For $r\ge2$ take as tests all unitary
cusps $Y$ over $E$ of rank $t\le\lfloor r/2\rfloor$. The formal
restriction satisfies Lemma~\ref{lem:local}. By \eqref{eq:projection}
its twist by $Y^\vee$ is
\[
         \Lambda_E(s,\BC X\times Y^\vee)
           =\prod_{\pi\in\AI Y}\Lambda_F(s,X\times\pi^\vee),
\]
where the product includes multiplicities.

Suppose first that no $\AI Y$ contains $X[u]$ for any $u\in\R$.
The factors on the right are entire and bounded in finite vertical
strips by Rankin--Selberg theory. The same holds for their duals.
Lemma~\ref{lem:projection} identifies the complete functional equations
with the prescribed ones over $E$. Theorem~\ref{th:converse} gives a
cusp, which is unitary because its central character is unitary.

In the other case absorb the imaginary norm shift into $Y$ and
remove exactly one copy of $X$. Write
\begin{equation}\label{eq:remainderB}
                 \AI Y=X+R,\qquad
  0\le\rk R=dt-r\le d\lfloor r/2\rfloor-r\le\lfloor r/2\rfloor.
\end{equation}
The remaining list $R$ is positive, possibly empty, even if $X$
occurred more than once. The signed list
\[
                           Z=\BC\AI Y-\BC R
\]
is defined by the known composite and the lower-rank restrictions.
Its local virtual parameters are those of $\BC X$ at every place.

If a cusp $D$ had negative coefficient in $Z$, it would occur in
$\BC R$, so $\rk D\le\lfloor r/2\rfloor$. Thus $\AI D$ is already
a positive list. Lemma~\ref{lem:pair} gives
\[
                         m_Z(D)=(Z,D)_E=(X,\AI D)_F\ge0 .
\]
This contradiction proves positivity. The local identities for
virtual parameters now give actual isomorphisms.
\end{proof}

\subsection{The induction step}

\begin{lem}\label{lem:ind}
Assume the same composites. Suppose $\AI$ has been constructed in
all input ranks below $m$ and $\BC$ through rank $\lfloor dm/2\rfloor$.
Then $\AI Y$ is a positive isobaric list for every rank-$m$ unitary
cusp $Y$ over $E$.
\end{lem}
\begin{proof}
Test the rank-$dm$ formal induction against all unitary cusps $X$
over $F$ of rank $r\le\lfloor dm/2\rfloor$. The product
$\Lambda_F(s,\AI Y\times X^\vee)$ equals
$\Lambda_E(s,Y\times(\BC X)^\vee)$ by the projection formula.
If no $\BC X$ contains $Y[u]$ for any $u\in\R$, the ordinary complete
Rankin--Selberg products and their duals satisfy all required analytic
conditions. Lemmas~\ref{lem:local} and~\ref{lem:projection} and
Theorem~\ref{th:converse} yield a unitary cusp.

Otherwise twist $X$ to arrange
\begin{equation}\label{eq:remainderI}
             \BC X=Y+S,\qquad
             0\le\rk S=r-m\le\lfloor m/2\rfloor .
\end{equation}
Remove just one copy of $Y$. Form $W=\AI\BC X-\AI S$ using the
composite and earlier inductions. This signed list realizes the
formal induction at every place. A negative constituent $D$ would
occur in $\AI S$, giving
$\rk D\le d\lfloor m/2\rfloor\le\lfloor dm/2\rfloor$.
Hence $\BC D$ is known and
\[
                       m_W(D)=(W,D)_F=(Y,\BC D)_E\ge0
\]
by Lemma~\ref{lem:pair}. This proves positivity.
\end{proof}

\subsection{Termination and towers}

\begin{proof}[Proof of Theorem~\ref{th:main} from Theorem~\ref{th:converse}]
Run the argument first for quadratic extensions and then for cubic
extensions. At each stage the composites are available in every
rank by Proposition~\ref{prop:composites}. Start with restriction
in rank one. Before constructing induction in input rank $m$,
construct any missing restrictions through rank $\lfloor dm/2\rfloor$
in increasing order. Every induction used in these restrictions
has input rank at most
\begin{equation}\label{eq:bound}
             \left\lfloor\frac{\lfloor dm/2\rfloor}{2}\right\rfloor
                        =\lfloor dm/4\rfloor<m .
\end{equation}
Thus Lemma~\ref{lem:rest} applies at each such rank and then
Lemma~\ref{lem:ind} applies at $m$. The empty remainder causes no
exception at $m=1$. The resulting lists are unique by the pairing
argument of Section~\ref{sec:parameters}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:tower}]
Apply the two transfers to each constituent, proceeding upwards for
restriction and downwards for induction. Transitivity of restriction
and induction, with the sum over all completions at each step,
gives the required local identities. Norm twists commute with the
operations by Lemma~\ref{lem:local}. This also specifies the answer
for cuspidal inputs obtained by arbitrary common complex norm twists
of unitary cusps.
\end{proof}

For example, on a nonnormal cubic the trivial character induces to
$\one_F+\AI_{K/F}\chi$ by \eqref{eq:permutation}. Here the two
conjugates of $\chi$ are distinct, so the quadratic induction is
cuspidal. This example explains why the pole branch is necessary
already in rank one. In degree four the left side of
\eqref{eq:bound} equals $m$, and the bound on the remainder in
\eqref{eq:remainderI} can also reach $m$. This recursion stops at
degree three.

\section{Whittaker sums and the projection identity}\label{sec:analytic}

We turn to Theorem~\ref{th:converse}. Rank two is the classical
converse theorem of Jacquet and Langlands \cite{jlang}.
We work in rank $n\ge3$ and write $r=\lfloor n/2\rfloor$.
Let $N_n$ be the upper unitriangular group, fix a nontrivial
unitary character $\psi$ of $\A_F/F$, and put
\[
        \psi_N(u)=\psi\left(\sum_{i=1}^{n-1}u_{i,i+1}\right).
\]
From here on $\A$ denotes $\A_F$. At infinity take the
smooth Casselman--Wallach globalizations with continuous Whittaker
functionals as in \cite[\S2]{jl}. Let $W$ range over the span of
pure tensors in the Whittaker model, using the normalized spherical
vectors at almost all finite places. This space is stable under
all right translations.

Let $P_n$ be the group of matrices with last row $e_n^*$ and
$Q_n$ the group with first column $e_1$. Define
\begin{equation}\label{eq:sums}
 U(g)=\sum_{\gamma\in N_n(F)\backslash P_n(F)}W(\gamma g),
 \qquad
 V(g)=\sum_{\gamma\in N_n(F)\backslash Q_n(F)}W(\gamma g).
\end{equation}
The sums are invariant on the left under the rational stabilizers
of $H_0=\ker e_n^*$ and $L_0=Fe_1$, respectively. Indeed their
mirabolic invariances follow by reindexing, and rational central
elements act trivially by the central character assumption.

\subsection{Convergence for smooth translates}

We recall the estimates underlying \eqref{eq:sums} to specify the
space on which we make successive integrations. The basic
mirabolic summation and constant-term assertion is
\cite[Lemma~6.1]{cps1}. The following bounds also give moderate
growth for all fixed archimedean derivatives in the unitary setting.

At a place $v$ use Iwasawa coordinates $u t k$ with $t$ diagonal
and $s_i=t_i/t_{i+1}$. Use normalized absolute values, so the
complex absolute value is the square of the ordinary modulus.
At a finite place, invariance of a given vector under a sufficiently
deep principal congruence subgroup implies
$|s_i|_v\le c_v$ on the Whittaker support. This follows by moving
the simple-root subgroups of that congruence subgroup across $t$,
using normality in the maximal compact. At good places $c_v=1$.

At a fixed exceptional finite place the Whittaker function is
bounded on this support. To see this, write $t=z t_0 b$ with $z$
central, $t_0$ from a fixed finite list and $b$ diagonal with
$|b_i/b_{i+1}|_v\le1$, absorbing units in $k$. For a vector $\xi$
put $\xi_0=\Pi_v(k)\xi$. Take a common principal congruence subgroup
$K(c)$ so small that it fixes all these $\xi_0$ and each
$t_0(K(c)\cap N_n)t_0^{-1}$ is in the character kernel.
For the Whittaker functional $\lambda$,
\[
 \lambda\Pi_v(t_0)\Pi_v(b)\xi_0
   =\lambda\Pi_v(t_0)\operatorname{Av}_{K(c)}\Pi_v(b)\xi_0 .
\]
Indeed factor an element of $K(c)$ in upper unipotent, diagonal,
lower unipotent order. The upper factor acts trivially on the
functional after conjugation by $t_0$. Conjugation by $b^{-1}$
carries the diagonal and lower factors back into $K(c)$.
The average is a contraction in a unitary realization and belongs
to a finite-dimensional fixed space, where the functional is bounded.
The central factor has modulus one.

At good places the Casselman--Shalika formula \cite{cs} gives
$|W_v(tk)|\le\prod_{i<n}|s_i|_v^{-C}$ with a fixed exponent and
no leading constant. In fact, after removing the center, the
partition has size $\sum_{i<n}i\,\ord_v(s_i)$. The sum of the Schur
coefficients is at most $n$ to this power by the tableau formula,
and the half modulus of the Borel is at most one. The assumed
Satake bounds give the result.

At infinity set
\[
 S=\prod_{v\mid\infty}\prod_{i<n}\max(1,|s_i|_v).
\]
The bound is $p_A(\xi)\|t\|_\infty^B S^{-A}$ for arbitrary $A>0$,
a continuous seminorm $p_A$ and fixed $B$, using a norm controlling
$t$ and $t^{-1}$. Moderate growth of the representation applied to
the continuous Whittaker functional fixes $B$. Repeated right
differentiation in a simple upper root at $t$ supplies powers of
the differential of $\psi_v(s_i x)$. Among a fixed real basis of
root directions one has magnitude at least a fixed multiple of the
ordinary modulus of $s_i$. Use twice the order for normalized complex
absolute values. The compact factors only change the seminorm.
The same estimate holds after any fixed right differentiation.

To sum, write representatives in the first sum as
$\diag(\gamma,1)$, $\gamma\in N_{n-1}(F)\backslash G_{n-1}(F)$.
Set $H(g)=\prod_v\max(1,\|g_v\|,\|g_v^{-1}\|)$, with sup norms
at finite places and normalized Euclidean norms at infinity.
For the Iwasawa coordinates of $\diag(\gamma,1)g$ the norm of
the wedge of rows $j,\ldots,n$ is
\begin{equation}\label{eq:wedge}
 d_{j,v}=|t_n|_v^{n-j+1}\prod_{i=j}^{n-1}|s_i|_v^{i-j+1}.
\end{equation}
The last row is unchanged from $g$. Thus the product of the local
maxima of $1,|t_n|_v,|t_n|_v^{-1}$ is bounded by a fixed power
of $H(g)$. Equation \eqref{eq:wedge} and the support bounds give
$\prod_v\max(1,d_{j,v})\ll(H(g)S)^{O_n(1)}$.
The original rational wedge is nonzero. The product formula and
the exterior norm of $g^{-1}$ give $\prod_v d_{j,v}\ge H(g)^{-n}$.
The analogous product for $d_{j,v}^{-1}$ is therefore polynomially
bounded as well. Taking ratios gives the same control for $t_i,s_i$
and their inverses, so each summand is bounded by
$p'_A(\xi)(H(g)S)^{C_1}S^{-A}$ with $C_1$ independent of $A$.

The original rational wedges have joint affine height bounded by
a fixed power of $H(g)S$. They determine the coset of $\gamma$ by
recovering successive rows modulo the rows below them. Over $F$
there are polynomially many tuples of fixed length and affine
height at most $T$. Indeed the norm of the common denominator ideal
is at most $T$, and this positive integer clears the denominators.
After multiplication, all archimedean coordinates are bounded by a
fixed power of $T$, so lattice counting suffices. Summation over
dyadic ranges of $S$ with $A$ sufficiently large proves absolute
locally uniform convergence and moderate growth with derivatives.
The reversed transpose-inverse gives the corresponding assertion
for $V$.

\subsection{The periods available from complete twists}

For a rational unipotent group $D$ put $[D]=D(F)\backslash D(\A)$
and use probability Haar measure. If $f$ is left $D(F)$-invariant
and $\chi$ is an automorphic character of $D(\A)$, write
\[
         C_{D,\chi} f(g)=\int_{[D]} f(ug)\chi(u)^{-1}\,du,
            \qquad C_D=C_{D,1}.
\]
Every vanishing below is an identity for all right arguments $g$.
Set $f=U-V$. It has the following properties.
\begin{enumerate}
\item It is invariant on the left under the rational matrices fixing
both $e_1$ and $e_n^*$.
\item Its constant term along every standard maximal parabolic radical
vanishes. This holds for $U$ by \cite[Lemma~6.1]{cps1} and for $V$
by the automorphism $g\mapsto w_n\,{}^tg^{-1}w_n$, with $w_n$ the
reversing permutation matrix.
\item Every nondegenerate upper unitriangular coefficient vanishes.
For $\psi_N$ each sum has coefficient $W(g)$. In the first sum,
integration along the last column forces
$e_{n-1}^*\gamma=e_{n-1}^*$. Iterating on the resulting mirabolic
quotient leaves the identity. Apply reversed transpose-inverse to
the second sum, using the inverse character. Rational diagonal
conjugation gives all nonzero rational simple-root weights.
\end{enumerate}

For any $k\ge2$ consider a continuous function in rank $k$ with
distinguished nonzero rational vector $e$ and covector $h$ satisfying
$h(e)=0$. In a basis with $e=e_1$, $h=e_k^*$ we call the preceding
three properties the \emph{endpoint conditions}. They apply in
every such adapted basis by rational invariance. For
$1\le j\le k-2$, let $Y_{k,j}$ be the full upper unipotent radical
of block type $(j+1,1,\ldots,1)$ and put $i=j+2$. Denote by
$\cJ(k,j)$ the identities
\begin{equation}\label{eq:J}
 C_{Y_{k,j},\chi}f=0,\qquad
 \chi(y)=\psi\left(c_1y_{1i}
                +\sum_{\ell=i}^{k-1}c_\ell y_{\ell,\ell+1}\right),
                  \quad c_1,c_\ell\in F^\times .
\end{equation}
An empty sum is zero. These identities also transport under changes
of adapted basis.

\begin{prop}\label{prop:projections}
For $f=U-V$ in rank $n$, the complete twist conditions imply
$\cJ(n,j)$ for every $1\le j\le r$.
\end{prop}
\begin{proof}
Apply the Cogdell--Piatetski-Shapiro projection theorem in
\cite[Theorem~2.2]{jl}. Its hypotheses $A(n,0),\ldots,A(n,j)$
are the central character condition and the complete twist
conditions through rank $j$, with the convergence bounds above.
For the radical $Y_{n,j}$ and the restriction of $\psi_N$, the
theorem equates the projections of $U$ and $V(\alpha_j\,\cdot)$,
where $\alpha_j$ cycles the first $j+1$ basis vectors and sends
$e_{j+1}$ to $e_1$. It fixes all later basis vectors and belongs
to $P_n(F)$. Replace the argument by $\alpha_j^{-1}g$ and conjugate
the radical by $\alpha_j$. The radical is normalized and the first
character coordinate moves from $(j+1,j+2)$ to $(1,j+2)$.
The other coordinates stay unchanged. The invariance of $U$ and
rational diagonal rescaling now give \eqref{eq:J}.
\end{proof}

The rectangular part of $Y_{k,j}$ is retained in \eqref{eq:J}.
We use only the projection in \cite[Theorem~2.2]{jl}. For clarity,
a general lower shear cannot simply be dropped in a conjugation.
When $xX=0$ direct multiplication gives
\[
 \begin{pmatrix}1&0\\X&1\end{pmatrix}
 \begin{pmatrix}1&x\\0&u\end{pmatrix}
 \begin{pmatrix}1&0\\-X&1\end{pmatrix}
       =\begin{pmatrix}1&x\\(1-u)X&u+Xx\end{pmatrix}.
\]
The term $(1-u)X$ can be nonzero, for example with $x=0$,
$u=1+E_{12}$ and $X=e_2\beta$ for a nonzero row $\beta$.
The next section uses only an upper row operation.

\section{Removing two endpoint coordinates}\label{sec:contract}

Here and in Section~\ref{sec:blocks}, work in an arbitrary rank $k$
with the endpoint conditions of Section~\ref{sec:analytic}. A bound
on the identities $\cJ(k,j)$ through an integer $b$ means that they
are assumed for $1\le j\le b$. This requirement is empty if $b<1$.

\subsection{Integration in stages}

We give the two integration rules used throughout. Let $D\triangleleft E$
be rational unipotent groups and suppose that $f$ is left invariant
under $E(F)$. A character of $D(\A)$ extending to an automorphic
character $\chi$ of $E(\A)$ can be integrated first on $[D]$.
The function
\[
      x\longmapsto \chi(x)^{-1} C_{D,\chi|_D}f(xg)
\]
descends to $[E/D]$. This follows from rational invariance and the
character equivariance of the inner integral. If $E/D$ is a vector
group and all coefficients for the extensions of this character
vanish, compact Fourier uniqueness on $[E/D]$ gives
$C_{D,\chi|_D}f(g)=0$. We always use the full set of rational
frequencies under the duality given by $\psi$.

We also use the implication
\begin{equation}\label{eq:subgroup}
                D\subset E,\quad C_D f\equiv0
                      \quad\Longrightarrow\quad C_E f\equiv0
\end{equation}
for rational unipotent subgroups, without requiring normality in
one step. In the Lie algebra of $E$ every proper subalgebra has
strictly larger normalizer. Indeed take the first term of the
ascending central series not contained in the subalgebra. A vector
in that term outside the subalgebra normalizes it. Enlarge by this
one vector at a time and exponentiate over $F$. Integration along
the resulting normal inclusions proves \eqref{eq:subgroup}.

\subsection{The outer row and column}

For $k\ge3$ put $F^k=Fe\oplus M\oplus Fv$, where $h(v)=1$ and
$M\subset\ker h$. Let $R$ be the unipotent radical of type
$(1,k-2,1)$ and let $Z$ be its center. Write
\[
 R=\left\{
   \begin{pmatrix}1&x&z\\0&1&y\\0&0&1\end{pmatrix}
       :x\in M^*,\ y\in M,\ z\in F\right\},
                  \qquad Z=\{x=y=0\}
\]
in rational coordinates, using the same notation after extension
to the adeles. The characters of $R/Z$ are indexed by
$a\in M$ and $b\in M^*$. Set
\begin{equation}\label{eq:coeff}
                   C_{a,b}=C_{R,\psi(xa+by)}f .
\end{equation}
If $a=0$, integration first on the outer row $(x,z)$ gives zero
by the constant term at the first maximal cut. If $b=0$, integrate
first on the last column $(y,z)$ instead.

\begin{lem}[Row operation]\label{lem:row}
Assume $\cJ(k,j)$ and put $i=j+2$,
$B=\langle e_2,\ldots,e_{j+1}\rangle$ in an adapted basis.
In \eqref{eq:J} one may set the entries of column $i$ in the rows
of $B$ equal to zero and retain vanishing of the coefficient on
the resulting subgroup. One may then adjoin the whole row
$\Hom(B,Fe_1)$ with an arbitrary character.
\end{lem}
\begin{proof}
The indicated column entries form a vector quotient of $Y_{k,j}$.
For a rational row $\beta\in B^*$ conjugate by the matrix adding the
row combination $\beta$ to row one, namely $1+e_1\beta$, with
$\beta$ extended by zero. This fixes the distinguished endpoints
and normalizes $Y_{k,j}$. If $y_{B,i}$ denotes the column in question,
the character acquires the factor
$\psi(c_1\beta y_{B,i})$. The other indicated coordinates do not
change. Since $c_1\ne0$, varying $\beta$ gives every frequency of
this vector quotient. Fourier uniqueness gives vanishing on its
kernel at every right translate. The row group normalizes this
kernel and preserves the restricted character. Integration in stages
now permits an arbitrary row character.
\end{proof}

For $j=k-2$, before adjoining the row in Lemma~\ref{lem:row} one
obtains all nontrivial coefficients of $Z$. For $j=k-3\ge1$, after
adjoining the row with trivial character, one obtains all
$C_{a,b}$ with $ba\ne0$. For this last assertion choose a basis of
$M$ ending with $a$ and beginning with a basis of $\ker b$. The
two indicated entries have character weights $1$ and $ba$.

\begin{lem}[Contraction]\label{lem:contract}
Suppose $a,b\ne0$ and $ba=0$. For every fixed $g$ the function
\[
                 t\longmapsto C_{a,b}(\diag(1,t,1)g),
                          \qquad t\in\GL(M)(\A),
\]
satisfies the endpoint conditions in rank $k-2$ with distinguished
vector $a$ and covector $b$. Each $\cJ(k,j)$ for $j\le k-4$
implies the corresponding $\cJ(k-2,j)$ for this function.
\end{lem}
\begin{proof}
Use a middle basis starting with $a$ and ending in a vector whose
dual coordinate is $b$. A rational matrix fixing both labels
preserves the character of $R$ by conjugation, giving rational
invariance. For a maximal cut of the middle basis, adjoining its
radical to $R$ gives a group containing the full ambient radical
at the same cut as a normal subgroup. The two character entries
$xa$ and $by$ are internal to opposite sides of the cut. The
character is therefore trivial on the ambient radical, and the
constant term vanishes by integration there first. Adjoining the
full upper unitriangular group in the middle with any generic
character gives an ambient generic character, whose coefficient
is zero.

For the projection statement use Lemma~\ref{lem:row} with $e_i=a$,
$e_{k-1}^*|_M=b$, and weights one on the initial and final edges.
This is possible since $i\le k-2$ and $ba=0$. Choose the row
character to be trivial. Reorder the middle basis as
\[
                     e_i,\ e_2,\ldots,e_{j+1},\
                              e_{i+1},\ldots,e_{k-1}.
\]
The missing entries of column $i$ are precisely what makes the
first $j+1$ middle coordinates a single diagonal block. All
rectangular entries from later blocks are still present. The
resulting group is the semidirect product of the full $R$ with
the middle $Y_{k-2,j}$, and its character on $R$ is $\psi(xa+by)$.
The remaining character has the form \eqref{eq:J} in the indicated
middle basis with all required nonzero weights free. Integrating
on $R$ first gives $\cJ(k-2,j)$.
\end{proof}

\begin{prop}\label{prop:central}
Under the endpoint conditions, projections through $k-3$ give
$C_Z f=0$, and projections through $k-2$ give $f=0$.
For $k=2$ put $Z=N_2$.
\end{prop}
\begin{proof}
Induct simultaneously on $k$. In rank two the zero and nonzero
Fourier coefficients of $N_2$ vanish by the endpoint conditions.
For $k\ge3$, expand the central average along $R/Z$. Zero labels
in \eqref{eq:coeff} were treated above. In rank three both nonzero
labels give an ambient generic character. In larger rank the case
$ba\ne0$ follows from $\cJ(k,k-3)$ by Lemma~\ref{lem:row}.
For $a,b\ne0$ and $ba=0$, Lemma~\ref{lem:contract} gives projections
through $k-4=(k-2)-2$ in rank $k-2$. The induction hypothesis gives
full vanishing there. Fourier uniqueness on $R/Z$ now proves
$C_Z f=0$. The extra identity $\cJ(k,k-2)$ supplies the nontrivial
central characters by Lemma~\ref{lem:row}. Inversion on $Z$ gives
$f=0$.
\end{proof}

\section{Constant terms for a block decomposition}\label{sec:blocks}

Let $A_0,\ldots,A_s$ be nonzero rational blocks in a direct sum
decomposition of $F^k$, with $s\ge1$, $e\in A_0$ and $h$ supported
on $A_s$. In the upper block unitriangular group define
\begin{equation}\label{eq:groups}
 \begin{aligned}
 K_s&=\{u:u_{ij}=0\text{ whenever }j-i=1\},\\
 D_s(h)&=K_s\cdot\{1+t h:t\in A_{s-1}\}.
 \end{aligned}
\end{equation}
Thus $K_s$ contains precisely the free blocks of gap at least two.
It is the kernel of the map to the additive group of adjacent
blocks. The rank-one operator $t h$ maps the final block to the
preceding one. The groups in \eqref{eq:groups} fix both endpoints.

\begin{prop}\label{prop:blocks}
Suppose $f$ satisfies the endpoint conditions and the identities
$\cJ(k,j)$ through $k-s-2$. Then
\[
                             C_{D_s(h)}f=0
\]
for every such rational decomposition.
\end{prop}
\begin{proof}
Induct on $s$. If $s=1$, $D_1(h)$ contains the central group
$1+Feh$ in adapted coordinates. Apply Proposition~\ref{prop:central}
and \eqref{eq:subgroup}.

For $s\ge2$ write $A_0=Fe\oplus B$, $A_s=C\oplus Fv$ with
$C=\ker(h|_{A_s})$ and $h(v)=1$. Use $e,v$ as outer coordinates
and write $R_0=R\cap D_s(h)$. This subgroup contains $Z$.
The outer row $x$ of $R_0$ excludes precisely the sources $B,A_1$.
The outer column $y$ excludes precisely the target $C$. In fact
the allowed target $A_{s-1}$ in this column comes from the extra
term $t h$ in \eqref{eq:groups}. Thus $R/R_0$ is a vector group,
and its characters are exactly
\begin{equation}\label{eq:labels}
                     a\in B\oplus A_1,\qquad b\in C^* ,
\end{equation}
extending $b$ by zero on all other blocks. Every such pair satisfies
$ba=0$.

If $s=2$ put $D'=1$. For $s\ge3$ decompose the middle space into the following
$s-1$ blocks.
\[
 A'_0=B\oplus A_1,\quad A_2,\ldots,A_{s-2},\quad
                  A'_{s-2}=A_{s-1}\oplus C .
\]
The interior list is empty for $s=3$. Let $D'$ be generated by
$K_{s-2}$ for these blocks and all maps from $C$ to $A'_{s-3}$,
extended by zero on the other summands. They all have original
block gap at least two. For $s=3$ their target is $B\oplus A_1$,
still at distance at least two from $C\subset A_3$.
Thus $D'\subseteq D_s(h)$. Moreover $D'$ fixes $B\oplus A_1$
pointwise and preserves projection to $C$. It fixes all labels
in \eqref{eq:labels} and acts trivially on $R/R_0$.

We show that $C_{D'} C_{a,b}=0$ at every argument for each
label in \eqref{eq:labels}. If one label is zero this follows
directly from the maximal constant terms. Otherwise apply
Lemma~\ref{lem:contract}. For $s=2$ the available projections
through $k-4$ give full vanishing in rank $k-2$ by
Proposition~\ref{prop:central}. For $s\ge3$, the required bound
after contraction is
\[
                       (k-2)-(s-2)-2=k-s-2\le k-4 .
\]
The induction hypothesis gives zero constant term on the middle
$D_{s-2}(b)$, which lies in $D'$ since $b$ is supported on $C$.
The whole $D'$ fixes the contracted endpoints, so \eqref{eq:subgroup}
gives the assertion. The same $D'$ has been used for every $b$.

Finally, $R_0\rtimes D'$ is normal in $R\rtimes D'$ with quotient
$R/R_0$. Indeed $R_0$ contains the commutator group of $R$ and
$D'$ acts trivially on this quotient. The vanishings just obtained
are all Fourier coefficients on this vector quotient, by integration
on $R$ first. Inversion gives $C_{R_0\rtimes D'}f=0$.
Since $R_0\rtimes D'\subseteq D_s(h)$, equation~\eqref{eq:subgroup}
proves the result.
\end{proof}

\section{Comparison of rational lines}\label{sec:invert}

We complete the proof of Theorem~\ref{th:converse}. For $n=3,4$ the
inequality $\lfloor n/2\rfloor\ge n-2$ allows us to apply
Propositions~\ref{prop:projections} and~\ref{prop:central} directly
to conclude $U=V$. Henceforth take $n\ge5$.

For a rational hyperplane $H$ and a rational line $L$ in $F^n$
write
\[
        U_H(g)=U(qg),\qquad V_L(g)=V(pg),
           \qquad qH=H_0,\quad pL=L_0 ,
\]
where $p,q\in G_n(F)$. The stabilizer invariances make these functions
independent of the choices. If $L\subset H$ both labels can be moved
simultaneously by one change of basis. The difference $U_H-V_L$
therefore satisfies the preceding results with $e$ spanning $L$ and
$h$ cutting out $H$. All simple-root weights in \eqref{eq:J} were
allowed, so scaling either endpoint has no effect.

\subsection{The last adjacent block}

Fix distinct rational lines $L,L'$ and put $A_0=L+L'$. Define
\[
                  Z_0=V_L-V_{L'},\qquad s=n-r-2,\quad
                  r=\lfloor n/2\rfloor .
\]
Take any rational decomposition starting with $A_0$ in which
$\dim A_i=2$ for $i<s$. The remaining dimension is
\begin{equation}\label{eq:last}
             \dim A_s=n-2s=
             \begin{cases}
                 3,&n\text{ odd},\\
                 4,&n\text{ even}.
             \end{cases}
\end{equation}
Here $s\ge1$. Every nonzero $h\in A_s^*$ extended by zero on the
earlier blocks cuts out a hyperplane containing both lines.
By Proposition~\ref{prop:blocks}, applied with the same hyperplane
and the two different lines, we have
\begin{equation}\label{eq:both}
                           C_{D_s(h)} Z_0=0 ,
\end{equation}
since the required bound $n-s-2$ equals $r$.

Consider the $K_s$-average of $Z_0$ along the vector group
$X=\Hom(A_s,A_{s-1})$. It is periodic under rational translations
because $X$ normalizes $K_s$ and both groups fix $A_0$ pointwise.
Each frequency is represented under the trace pairing by a map
$T:A_{s-1}\to A_s$. By \eqref{eq:last} there exists a nonzero
$h\in A_s^*$ with $hT=0$, since $T$ has rank at most two.
For $t\in A_{s-1}$ the pairing with $th$ is
$\tr(Tth)=hTt=0$. Integrating first over that subgroup and $K_s$
therefore kills this coefficient by \eqref{eq:both}. Fourier
uniqueness gives
\begin{equation}\label{eq:Ks}
                           C_{K_s} Z_0=0
\end{equation}
for every indicated decomposition. The freedom to choose $h$ for
each frequency is exactly where the strict dimension inequality
$\dim A_s>2$ is used.

\subsection{Removing the other blocks}

Suppose that for some $2\le j\le s$ one has $C_{K_j}Z_0=0$ for
every decomposition into $j+1$ blocks starting with the fixed $A_0$
and having every block except the last of dimension two.
Choose a coarser decomposition ending in $A_{j-2},M$. Expand
$C_{K_{j-1}}Z_0$ along $X=\Hom(M,A_{j-2})$. As above, rational
periodicity follows from normalization and pointwise fixation
of $A_0$.

Given a frequency $T:A_{j-2}\to M$, choose a rational plane
$P\subset M$ containing its image and a complement $Q$, so that
$M=P\oplus Q$. For this refinement the two groups satisfy
\[
                 K_j=K_{j-1}\rtimes\Hom(Q,A_{j-2}).
\]
Indeed the only new allowed block goes from $Q$ across $P$ to
$A_{j-2}$. The frequency is trivial on it. Integrating there
first uses the vanishing of the refined $K_j$-average at every
translate. Thus all frequencies vanish and
$C_{K_{j-1}}Z_0=0$. Descend from \eqref{eq:Ks} to $K_1=\{1\}$.
For $s=1$ no refinement is needed. We have proved
\[
                           V_L(g)=V_{L'}(g)
               \qquad\text{for all rational lines }L,L'.
\]

\begin{proof}[Completion of the proof of Theorem~\ref{th:converse}]
The equality of line labels shows that $V$ is left invariant under
$G_n(F)$, since $V(\gamma g)=V_{\gamma^{-1}L_0}(g)$.
In ranks three and four this follows instead from $U=V$ and
generation by the two rational mirabolics and the center.

The map from the Whittaker model to functions given by $W\mapsto V$
commutes with right translations. Section~\ref{sec:analytic} gives
smoothness and moderate growth for the archimedean compact-finite
vectors, and the Lie algebra center acts through the prescribed
infinitesimal character. All proper constant terms vanish by the
maximal constant terms and rational conjugation. These functions
are therefore cuspidal automorphic forms. Their generic coefficient
recovers $W$, so the map is injective. It realizes the prescribed
representation, including all its local factors.
\end{proof}

This proves the analytic criterion used in
Section~\ref{sec:recursion}, and hence Theorem~\ref{th:main} and
Corollary~\ref{cor:tower}. The two numerical restrictions in the
argument are distinct. In even rank $n=2r$, reducing the twist
bound to $r-1$ would leave a final block of dimension two in
\eqref{eq:last}. An invertible frequency would have no nonzero
annihilating covector. Independently, in degree four the recursive
rank in \eqref{eq:bound} can equal the input rank. Neither argument
gives a reduction for an arbitrary quartic extension.


\newpage
\begingroup
\small
\begin{thebibliography}{99}

\bibitem{ac}
J.~Arthur and L.~Clozel, \emph{Simple Algebras, Base Change, and the
Advanced Theory of the Trace Formula}, Annals of Mathematics Studies,
vol.~120, Princeton University Press, 1989.

\bibitem{br}
A.~I.~Badulescu and D.~Renard,
\emph{Unitary dual of $\GL_n$ at archimedean places and global
Jacquet--Langlands correspondence},
\href{https://arxiv.org/abs/0905.4143}{arXiv:0905.4143}.

\bibitem{barez}
S.~Barez, \emph{The global converse theorem for $\GL_n$ with twists
through half the rank}, preprint, 2026.
\href{https://hexagonmath.org/2612.03098v1}{HexagonMath 2612.03098v1}.

\bibitem{cs}
W.~Casselman and J.~Shalika,
\href{https://www.numdam.org/item/CM_1980__41_2_207_0/}{\emph{The
unramified principal series of $p$-adic groups. II. The Whittaker
function}}, Compos. Math. \textbf{41} (1980), 207--231.

\bibitem{chai}
J.~Chai, \emph{A proof of Jacquet's global converse conjecture},
preprint, 2026.
\href{https://hexagonmath.org/pdf/2612.04236v2}{HexagonMath 2612.04236v2}.

\bibitem{cog}
J.~W.~Cogdell,
\href{https://people.math.osu.edu/cogdell.1/pcmi-www.pdf}{\emph{$L$-functions
and converse theorems for $\GL_n$}}, in \emph{Automorphic Forms and
Applications}, IAS/Park City Math. Ser. \textbf{12}, Amer. Math. Soc.,
Providence, RI, 2007, 97--177.

\bibitem{cps1}
J.~W.~Cogdell and I.~I.~Piatetski-Shapiro,
\href{https://doi.org/10.1007/BF02698889}{\emph{Converse theorems
for $\GL_n$}}, Publ. Math. Inst. Hautes \'Etudes Sci.
\textbf{79} (1994), 157--214.

\bibitem{cps2}
J.~W.~Cogdell and I.~I.~Piatetski-Shapiro,
\href{https://doi.org/10.1515/crll.1999.507.165}{\emph{Converse
theorems for $\GL_n$, II}}, J. Reine Angew. Math.
\textbf{507} (1999), 165--188.

\bibitem{deligne}
P.~Deligne, \emph{Les constantes des \'equations fonctionnelles des
fonctions $L$}, in \emph{Modular Functions of One Variable II},
Lecture Notes in Math. \textbf{349}, Springer, Berlin, 1973, 501--597.

\bibitem{goel}
D.~Goel, \emph{Langlands base change breaks the normality barrier
in solvable extensions}, preprint, 2026.
\href{https://hexagonmath.org/pdf/2612.02004v1}{HexagonMath 2612.02004v1}.

\bibitem{goss}
D.~Gourevitch, O.~Offen, S.~Sahi and E.~Sayag,
\emph{Existence of Klyachko models for $\GL(n,\R)$ and $\GL(n,\C)$},
J. Funct. Anal. \textbf{262} (2012), 3585--3601.
\href{https://arxiv.org/abs/1107.4621}{arXiv:1107.4621}.

\bibitem{jlang}
H.~Jacquet and R.~P.~Langlands, \emph{Automorphic Forms on $\GL(2)$},
Lecture Notes in Math. \textbf{114}, Springer, Berlin, 1970.

\bibitem{jl}
H.~Jacquet and B.~Liu,
\href{https://doi.org/10.1515/crelle-2018-0015}{\emph{A remark on a
converse theorem of Cogdell and Piatetski-Shapiro}},
J. Reine Angew. Math. \textbf{760} (2020), 195--212.
Numbering as in \href{https://arxiv.org/abs/1604.02033v3}{arXiv:1604.02033v3}.

\bibitem{jpss}
H.~Jacquet, I.~I.~Piatetski-Shapiro and J.~A.~Shalika,
\emph{Rel\`evement cubique non normal},
C. R. Acad. Sci. Paris S\'er. I Math. \textbf{292} (1981), 567--571.

\bibitem{wang}
J.~Wang, \emph{Strong Artin conjecture for generalized octahedral
representations in $\GL_3$}, preprint, 2026.
\href{https://arxiv.org/abs/2609.38231}{arXiv:2609.38231}.

\bibitem{wedhorn}
T.~Wedhorn, \emph{The local Langlands correspondence for $\GL(n)$
over $p$-adic fields}, \S\S1.2.2--1.2.3,
\href{https://arxiv.org/abs/math/0011210}{arXiv:math/0011210}.

\end{thebibliography}
\endgroup
\end{document}